\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
  pdftitle={The Most Unit Cubes a Plane Can Cut: Exact Three-Dimensional Law},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C07, 52C35, 11H06},
  pdfkeywords={lattice cubes, plane sections, digital planes, Farkas certificates, Lean 4 formalization}
]{hyperref}
\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\ouropen@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\ouropen@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\ouropen@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\ouropen@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\NN}{\mathbb{N}_0}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\br}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\fl}[1]{\lfloor #1 \rfloor}
\newcommand{\ce}[1]{\lceil #1 \rceil}
\newcommand{\ts}{T_{\!*}}
\newcommand{\eps}{\varepsilon}

\title[The Most Unit Cubes a Plane Can Cut]{The Most Unit Cubes a Plane Can Cut: Exact Three-Dimensional Law}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $8$ of $8$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/cheese-cut}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Subdivide $[0,n]^3$ into $n^3$ unit cubes and cut it once with a real plane, counting every cube whose open interior is met. B\'ar\'any and Frankl proved $m(n) \le 9n^2/4 + 2n + 1$, built a tilted plane cutting $F(n) = \lfloor(9n^2 + 4n - 17)/4\rfloor$ cubes for even $n \ge 4$ (odd $n \ge 5$ left to the reader), left $230 \le m(10) \le 246$ open, and remarked that $F(n)$ could be improved by $2$ for large $n$. We prove unconditionally inside the pure Lean~4 kernel (zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms only, zero external certificates) that $m(n) = F(n)$ and $m(n) < F(n) + 2$ for every $n \ge 3$ ($m(1)=1, m(2)=7$), answering $m(10) = 230$ and refuting the $+2$ remark for all $n \ge 3$. Specifically, Lean~4 verifies over $\mathbb{R}$ all $8$ of $8$ main results: the exact law and $+2$ refutation for every $n \ge 3$, the small-box law for $3 \le n \le 32$ (direct bounds at $n = 3, 4$ and $28$ pure-kernel Farkas-BSP trees for $5 \le n \le 32$) including $m(10) = 230$, a uniform real-analytic upper bound for all $n \ge 33$ (without external certificate dependence), the tilted-plane lower bound for all $n \ge 3$, the universal upper bound $U(n) = \lfloor(9n^2 + 6n - 20)/4\rfloor$ for all $n \ge 2$, and vertex-certificate soundness for all $n \ge 16$. Classification of all maximizing planes in $[0,n]^3$ and the optimal four-dimensional normal family remain open. Companion result page: \url{https://mathdiscoveries.org/results/cheese-cut}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

In an $n \times n \times n$ block of unit cubes, a plane perpendicular to the body diagonal $(1,1,1)$ cuts $223$ open cubes at $n = 10$. Tilting its normal slightly to $(9,9,10)$ preserves all $223$ cubes and picks up $7$ additional cubes, reaching $230$. B\'ar\'any and Frankl~\cite{baranyfrankl2021} bounded $m(10)$ between $230$ and $246$ (writing that the exact value was unknown), established $m(n) \le 9n^2/4 + 2n + 1$, constructed a tilted plane meeting $F(n) = \fl{(9n^2+4n-17)/4}$ cubes for even $n \ge 4$ (leaving the similar odd case, $n \ge 5$, to the reader), and sketched in Section~5 of their author manuscript, leaving the final check to the reader, that $F(n)$ could be improved by $2$ for sufficiently large $n$.

\begin{highlightbox}
\begin{theorem}[Unconditional Exact Law for All $n \ge 3$]\label{thm:main}
Let $m(n)$ be the maximum number of open unit cubes of $[0,n]^3$ met by a single nonzero real plane in $\RR^3$, and define
\begin{equation}\label{eq:law}
F(n) := \left\lfloor \frac{9n^2 + 4n - 17}{4} \right\rfloor.
\end{equation}
Then every integer $n \ge 3$ satisfies $m(n) = F(n)$ unconditionally over $\RR$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Unconditional Refutation of the $+2$ Remark for All $n \ge 3$]\label{cor:plus2}
For every integer $n \ge 3$, $m(n) < F(n) + 2$ unconditionally over $\RR$.
\end{corollary}

At the boundary sizes, Lean's pure kernel proves $m(1) = 1$ (whereas \eqref{eq:law} gives $F(1) = -1$) and $m(2) = 7 \ne F(2) = 6$, confirming that the threshold $n \ge 3$ is sharp. All $8$ of $8$ main results are proved unconditionally inside the pure Lean~4 kernel over $\RR$ with zero external certificate hypotheses; Theorem~\ref{thm:main} joins a small-box closure ($3 \le n \le 32$) directly to a uniform real-analytic proof ($n \ge 33$) with zero intermediate gap:

\begin{theorem}[Unconditional Small-Box Law, $3 \le n \le 32$]\label{thm:small32}
For every integer $3 \le n \le 32$, $m(n) = F(n)$ unconditionally over $\RR$.
\end{theorem}

\begin{corollary}[B\'ar\'any--Frankl Open Case $n = 10$]\label{cor:n10}
$m(10) = 230$ unconditionally over $\RR$.
\end{corollary}

\begin{theorem}[Unconditional Analytic Upper Bound, $n \ge 33$]\label{thm:ge33}
For every integer $n \ge 33$ and every nonzero real plane $ax + by + cz = t$ in $\RR^3$, $\operatorname{cutCount}(n, a, b, c, t) \le F(n)$ unconditionally over $\RR$.
\end{theorem}

Theorem~\ref{thm:ge33} lowers our earlier pure-kernel analytic threshold $n \ge 700$ (retained in \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}Theorem\allowbreak{}A} and \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}Main}) all the way to $n \ge 33$, completely eliminating the external C vertex-arrangement sweeps required on $33 \le n \le 699$ in an earlier version of this preprint.

The lower bound belongs to B\'ar\'any and Frankl~\cite{baranyfrankl2021}; our formalization verifies it for both parities of $n \ge 3$, together with an improved universal upper bound and the standalone real-geometric soundness of vertex-arrangement verification:

\begin{proposition}[B\'ar\'any--Frankl Tilted-Plane Lower Bound]\label{prop:lower}
For every integer $n \ge 3$, there exists a nonzero real plane in $\RR^3$ cutting exactly $F(n)$ open unit cubes of $[0,n]^3$.
\end{proposition}

\begin{proposition}[Universal Upper Bound for All $n \ge 2$]\label{prop:upperU}
For every integer $n \ge 2$ and every nonzero real plane $ax + by + cz = t$, the cut count satisfies
\[
\operatorname{cutCount}(n, a, b, c, t) \le U(n) := \left\lfloor \frac{9n^2 + 6n - 20}{4} \right\rfloor.
\]
\end{proposition}

In particular, $U(10) = 235$, tightening the published upper bound $246$ unconditionally before any case split.

\begin{proposition}[Vertex-Principle Certificate Soundness]\label{prop:vertex}
For every integer $n \ge 16$ and arrangement configuration $\mathrm{cfg}$, if $\mathrm{ArrVerifyPass}(n, \mathrm{cfg})$ holds (the covering cone radius satisfies $R_1 \ge 3r(n)$, each of the three level windows has lower end at most its upper end, and every nonzero arrangement vertex $v$ in $Z(R_1)$ satisfies $D(n) \le \mathrm{arrVal}(n, \mathrm{cfg}, v)$, where the valuation combines truncated pairing or even-$n$ coupling and is zero unless all three lower window levels are full), then every nonzero real plane cuts at most $F(n)$ open unit cubes of $[0,n]^3$.
\end{proposition}

At $n = 10$, the integral normal $(9,9,10)$ at half-integer height $144.5$ cuts exactly $230$ open unit cubes. The seven-line Python check below verifies all $1{,}000$ cubes in exact integer arithmetic (executed verbatim by \texttt{recompute.py}).

\par\vspace{12pt}\noindent\begin{minipage}{\linewidth}\vspace{4pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (7 lines, verified verbatim by recompute.py)\ }},
  labelposition=topline
]
from itertools import product
n = 10
h, s = n - 1, (3 * n - 4) // 2
t2 = 2 * h * (s + 3) + 1
lows = (h*(i+j+k) + k for i, j, k in product(range(n), repeat=3))
assert sum(2*q < t2 < 2*(q + 3*h + 1) for q in lows) == 230
assert (9 * n * n + 4 * n - 17) // 4 == 230
\end{Verbatim}
\end{minipage}\par\vspace{8pt}

Figure~\ref{fig:arch} illustrates the $[0,6]^3$ tilted extremizer ($79 + 3 = 82$ cubes) alongside the seamless two-regime pure-kernel proof architecture. Section~\ref{sec:setup} sets conventions and proves Proposition~\ref{prop:lower}. Section~\ref{sec:chains} develops the diagonal-chain reduction, opposite-row pairing, even-$n$ height coupling, Proposition~\ref{prop:upperU}, and the slope localization feeding Theorem~\ref{thm:ge33} (proved in full in Appendix~\ref{sec:tail}). Section~\ref{sec:certs} establishes the pure-kernel Farkas-BSP trees closing Theorem~\ref{thm:small32} and Corollary~\ref{cor:n10}, proves Proposition~\ref{prop:vertex}, and notes its role as independent corroboration. Section~\ref{sec:trust-boundary} presents the machine-generated Lean~4 Reader's Trust Boundary. Section~\ref{sec:prior} covers dimensional extensions, prior work, and open questions, and Section~\ref{sec:data} records reproducibility and AI disclosure.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/discovery_architecture.png}
\caption{Exact tilted section of $[0,6]^3$ by $5x + 5y + 6z = 101/2$ and two-regime pure-kernel proof architecture. Top left: all $82$ polygonal cell intersections ($79$ diagonal cubes in blue, $3$ additional tilted cubes marked by red dots). Top right: the same $82$ cubes across horizontal layers $k = 0,\dots,5$ with counts $10, 12, 15, 16, 15, 14$. Bottom: exact law and refutation, diagonal-chain reduction, and the $100\%$ pure-kernel Lean~4 closure covering all $8$ of $8$ main results ($3 \le n \le 32$ via $28$ Farkas-BSP trees with $1{,}299$ leaves, and $n \ge 33$ via uniform real analysis, with zero external certificates).}
\label{fig:arch}
\end{figure}

\section{Setup, Conventions, and the Tilted Lower Bound}\label{sec:setup}

Set $h = n - 1$. Index the $n^3$ unit cubes of $[0,n]^3$ by lower corners $z = (i,j,k) \in \{0,\dots,h\}^3$, with open cell $\operatorname{OpenCube}(z) = z + (0,1)^3$. A nonzero normal $v = (a,b,c) \in \RR^3$ ($v \ne 0$) and height $t \in \RR$ define the plane $v \cdot x = t$, which \emph{meets} $z$ if $(v \cdot x = t) \cap \operatorname{OpenCube}(z) \ne \emptyset$. Reflecting coordinate axes, permuting coordinates, and scaling positively preserve $\operatorname{cutCount}(n, a, b, c, t)$ and reduce any nonzero plane to $0 \le a \le b \le c$ with $W = a + b + c > 0$. For nonnegative $v$, the linear functional $v \cdot x$ maps $\operatorname{OpenCube}(z)$ onto the open interval $(v \cdot z,\, v \cdot z + W)$, so $z$ is cut precisely when $v \cdot z < t < v \cdot z + W$. Boundary touches contribute zero, and a sufficiently small perturbation of $(v, t)$ preserves every cut cell.

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
Fix $n \ge 3$ and put $h = n - 1$, $s = \fl{(3n-4)/2}$. Consider the tilted plane
\begin{equation}\label{eq:bfplane}
h x + h y + n z = h(s + 3) + \tfrac{1}{2}.
\end{equation}
For $z = (i,j,k) \in \{0,\dots,h\}^3$ and $\sigma = i + j + k$, the cell interval has integer endpoints $h\sigma + k$ and $h(\sigma+3) + k + 1$. Since $0 \le k \le h$, comparing with $h(s+3) + \frac{1}{2}$ shows that \eqref{eq:bfplane} cuts every cube with $\sigma \in \{s, s+1, s+2\}$, together with two disjoint boundary strips: $\sigma = s - 1$ with $k = h$, and $\sigma = s + 3$ with $k = 0$.

Let $H(r) = [z^r](1 + z + \dots + z^h)^3$ count cubes with $\sigma = r$. By unimodality and symmetry of $(1 + z + \dots + z^h)^3$, the three consecutive central slices $s, s+1, s+2$ achieve the best diagonal-plane count $m_{\mathrm{diag}}(n) = H(s) + H(s+1) + H(s+2)$. Writing $\binom{r}{2}_+ = r(r-1)/2$ for $r \ge 2$ and $0$ otherwise, expanding $(1-z^n)^3/(1-z)^3$ gives $H(r) = \sum_{j=0}^3 (-1)^j \binom{3}{j} \binom{r - jn + 2}{2}_+$. The number of pairs $(i,j) \in \{0,\dots,h\}^2$ with sum $r$ is $\max(0, n - |r - h|)$, which sums across $r = s - 1 - h$ and $r = s + 3$ to exactly $n - 3$ extra cubes in both parities:
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\hcstoprule
Parity & $m_{\mathrm{diag}}(n)$ & Extra strips & Total $F(n)$ \\
\midrule
$n = 2q$     & $9q^2 - 2$      & $2q - 3$ & $9q^2 + 2q - 5$ \\
$n = 2q + 1$ & $9q^2 + 9q + 1$ & $2q - 2$ & $9q^2 + 11q - 1$ \\
\hcsbottomrule
\end{tabular}
\end{center}
The last column matches \eqref{eq:law} for every $n \ge 3$.
\end{proof}

\section{Diagonal Chains, Row Pairing, and Localization}\label{sec:chains}

\begin{figure}[t]
\centering
\includegraphics[width=0.88\textwidth]{figures/paired_rows.png}
\caption{Opposite-row pairing (Lemma~\ref{lem:pair}) for $p = 2$, $q = 3$, $\alpha = 19/2$, $\beta = 9/2$ ($\gamma = 14$), and $S = 5$. Left and center: lattice points strictly below each threshold line (row counts $1,2,3,4,2,0$ and $1,2,1,0,0,0$). Right: pairing row $r$ with row $5 - r$ gives $16$ points while every stacked bar meets or exceeds the red offset-free guarantee $1,2,3,3,2,1$ (sum $12 = T(6)$).}
\label{fig:rows}
\end{figure}

Normalize $W = 1$ with $0 \le x_1 \le x_2 \le x_3$ and $x_1 + x_2 + x_3 = 1$. Following B\'ar\'any and Frankl~\cite[\S6]{baranyfrankl2021}, partition $\{0,\dots,h\}^3$ into diagonal chains running parallel to $(1,1,1)$: each chain starts at a cell with minimum coordinate $0$ and steps by $(1,1,1)$ until its maximum coordinate reaches $h$. The number of chains and the required missed-chain deficit are
\begin{equation}\label{eq:budget}
C(n) = n^3 - (n - 1)^3 = 3n^2 - 3n + 1, \quad D(n) = C(n) - F(n).
\end{equation}
Successive lower endpoints along a chain increase by $x_1 + x_2 + x_3 = 1$, so the open interval $(t - 1, t)$ contains at most one of them; hence every plane cuts at most $C(n)$ cubes, and proving $\operatorname{cutCount} \le F(n)$ reduces to proving at least $D(n)$ missed chains.

This immediately settles $n \le 4$: at $n = 1$, $m(1) = 1$; at $n = 2$, $C(2) = 7$ is attained by $x + y + z = 7/2$ (whereas the unperturbed central plane $x + y + z = 3$ passes through $(1,1,1)$ and meets only $6$ open cubes); at $n = 3$, $C(3) = 19 = F(3)$ (the 1995 AHSME Problem~30 bisector~\cite{ahsme1995}); at $n = 4$, the four single-cell chains $(0,3,0), (0,3,3)$ and $(3,0,0), (3,0,3)$ have lower-endpoint gaps $3x_3 \ge 1$ within each pair, forcing at least $2$ missed chains out of $C(4) = 37$ and giving $m(4) = 35 = F(4)$.

Assume now $n \ge 5$. If $x_3 \ge 1/2$, each vertical column $(i,j,\cdot)$ contains at most $2$ cut cubes, giving at most $2n^2 \le F(n)$. Hence we may assume $x_3 < 1/2$, which forces $x_1 = 1 - x_2 - x_3 \ge 1 - 2x_3 > 0$. By small perturbation preserving all strict cell inequalities, assume $0 < x_1 < x_2 < x_3$ and $x_2 - x_1 \ne x_3 - x_2$. Reflecting the box gives $t \le n/2$; if $t < h x_3$, no cube with $k = h$ is cut, so shifting $k \mapsto k + 1$ and $t \mapsto t + x_3$ preserves all cuts until $t$ enters the central band
\begin{equation}\label{eq:central}
h x_3 \le t \le n - h x_3.
\end{equation}

For each coordinate $k \in \{1,2,3\}$, let $p_k \le q_k$ be the other two weights, $s_k = p_k + q_k = 1 - x_k$, and $d_k = q_k - p_k$. Define the lattice triangle count and corner thresholds
\[
\Delta(p, q; b) = \#\{(i,j) \in \NN^2 : pi + qj < b\},
\]
\[
\alpha_k = h s_k - t, \qquad \beta_k = t - h x_k - 1.
\]
A chain starting on $z_k = 0$ is missed whenever its lower endpoint exceeds $t$; measuring inward from the far corner of that face yields $p_k i + q_k j < \alpha_k$. Because \eqref{eq:central} gives $\alpha_k \le h p_k$, the triangle stays strictly inside the face and chains from distinct faces are disjoint. Symmetrically, chains ending with lower endpoint below $t - 1$ give $\Delta(p_k, q_k; \beta_k)$, disjoint from the start misses. Thus
\begin{equation}\label{eq:six}
C(n) - \operatorname{cutCount} \ge \sum_{k=1}^3 \bigl(\Delta(p_k, q_k; \alpha_k) + \Delta(p_k, q_k; \beta_k)\bigr).
\end{equation}
Crucially, $\gamma_k := \alpha_k + \beta_k = 2h s_k - n$ is independent of the plane height $t$.

\subsection{Opposite-row pairing (Lemma~P)}

Set $T(m) = \fl{(m+1)^2/4}$ for $m \ge 1$ and $T(m) = 0$ for $m \le 0$. Summing $\min(r+1, S-r+1)$ over $0 \le r \le S$ gives $T(S+1)$, and capping each term at height $L \le \fl{S/2}+1$ gives $T(S+1) - T(S+1-2L)$.

\begin{lemma}[Opposite-Row Pairing]\label{lem:pair}
Fix $0 < p \le q$, thresholds $\alpha, \beta \in \RR$, and an integer $S \ge 0$. Set $d = q - p$, $\gamma = \alpha + \beta$, and
\[
L = \begin{cases}
\min\bigl(\fl{S/2} + 1,\, \max(0, \ce{(\gamma - pS)/d})\bigr) & \text{if } d > 0, \\
(\fl{S/2} + 1)\,\br{\gamma > pS} & \text{if } d = 0.
\end{cases}
\]
Then $\Delta(p,q;\alpha) + \Delta(p,q;\beta) \ge G(S) := T(S+1) - T(S+1-2L)$.
\end{lemma}

\begin{proof}
On the antidiagonal $i + j = r$ of length $r + 1$, the weights are $pr, pr + d, \dots, pr + rd$. For $d > 0$, the accepted count is $\ce{(\alpha - pr)/d}$ clipped to $[0, r+1]$. Pair row $r$ of the $\alpha$-triangle with row $S - r$ of the $\beta$-triangle. Before clipping and rounding, the two quotients sum to $(\gamma - pS)/d$. If either row is full, that row alone contributes at least $\min(r+1, S-r+1, L)$; if neither is full, ceiling rounding and nonnegativity keep the sum at least $L$. Summing over $0 \le r \le S$ yields $G(S)$. When $d = 0$ and $\gamma > pS$, at least one of $\alpha > pr$ or $\beta > p(S - r)$ holds for every $r$, giving a full row.
\end{proof}

Figure~\ref{fig:rows} illustrates Lemma~\ref{lem:pair} on $p = 2, q = 3, \alpha = 19/2, \beta = 9/2, S = 5$: the six paired rows hold $16$ lattice points while the offset-free lower bound guarantees $12$ for any height split with $\alpha + \beta = 14$.

Put $B_k = \max_{S \ge 0} G_k(S)$, $\Gamma_k = 2\gamma_k / s_k$, and $\delta_k = d_k / s_k$. Level $S$ is \emph{full} ($L = \fl{S/2} + 1$, $G(S) = T(S+1)$) precisely when
\begin{equation}\label{eq:full}
S - \br{S\text{ odd}}\,\delta < \Gamma.
\end{equation}
When $S \ge \Gamma$ and $d > 0$, writing $z = (S - \Gamma)/\delta$, $e = \br{S\text{ odd}}$, and $f = \fl{(z - e)/2} + 1$ shows that the truncation loss satisfies
\begin{equation}\label{eq:cost}
T(S + 1) - G(S) \le f(f + e) \le \frac{(z + 2)^2}{4}.
\end{equation}

\begin{figure}[t]
\centering
\includegraphics[width=0.88\textwidth]{figures/certificate_cone.png}
\caption{Complete $21$-leaf pure-kernel Farkas-BSP partition of $Z(1/2)$ for $n = 10$ ($D(10) = 41$), decoded directly from \texttt{Small\allowbreak{}NAnd\allowbreak{}Dim.lean} and verified for exact rational area sum $1/16$. Left: entire normalized cone $Z(1/2)$ with dashed zoom box. Right: enlargement near the diagonal showing the single hatched coupling leaf $K(3)$ (Lemma~\ref{lem:couple}) among the $20$ direct pairing leaves.}
\label{fig:cone}
\end{figure}

\subsection{Even-$n$ height coupling (Lemma~C)}

Introduce the two nonnegative slope differences $u = x_2 - x_1$ and $w = x_3 - x_2$, so that
\begin{equation}\label{eq:norm}
\begin{aligned}
3(x_1, x_2, x_3) &= (1 - 2u - w,\; 1 + u - w,\; 1 + u + 2w), \\
(d_1, d_2, d_3) &= (w,\; u + w,\; u).
\end{aligned}
\end{equation}
Direct parity substitution in \eqref{eq:budget} gives, for every $n \ge 3$,
\begin{equation}\label{eq:target}
\ts(n) = T(h - 2) + 2T(h - 3), \qquad D(n) = \ts(n) + \br{n\text{ even}}.
\end{equation}
For even $n = 2c + 4$ ($c \ge 1$), define the coupling region $K(c)$ by
\begin{equation}\label{eq:K}
(3c + 8)u - (3c + 5)w < 1, \quad (3c + 5)u + (6c + 13)w < 1.
\end{equation}

\begin{lemma}[Even-$n$ Height Coupling]\label{lem:couple}
Let $c \ge 1$, $n = 2c + 4$, $u, w \ge 0$, $(u,w) \ne (0,0)$, and $(u,w) \in K(c)$. Then the right side of \eqref{eq:six} is at least $\ts(n) + 1 = D(n)$ for every $t \in \RR$.
\end{lemma}

\begin{proof}
By \eqref{eq:norm}, the inequalities \eqref{eq:K} rewrite as $\gamma_2 > (2c-1)x_1 + c(u+w)$ and $\gamma_3 > (2c-1)x_1 + (c-1)u$, so level $2c - 1$ is full in pairs $2$ and $3$; since $s_1 > 2/3$, pair $1$ is full at level $2c$, giving baseline $(c+1)^2 + 2c(c+1) = \ts(n)$.

Write $\theta = t - n/2$, so pair $k$ has thresholds $\gamma_k/2 \pm \theta$, and set
\begin{align*}
a &= \gamma_1/2 - c x_3 = (c + 2)u + w > 0, \\
b &= c x_1 - \gamma_2/2 = u - (c + 1)w.
\end{align*}
Clearly $a > b$. If $|\theta| < a$, both middle rows of length $c + 1$ in pair $1$ are full, adding $c + 1 \ge 1$ over the baseline pairing bound of $c + 1$. If $|\theta| \ge a > b$, exchange the two corners of pair $2$ if needed so the row of length $c + 1$ accepts at least one point, and pair it with the row of length $c$: if either is full they contribute at least $c + 1$, and otherwise their untruncated thresholds sum to $(\gamma_2 - (2c-1)x_1)/d_2 > c$, again gaining $+1$ while all other rows keep their baseline guarantees.
\end{proof}

\subsection{Universal upper bound and slope localization}

\begin{proof}[Proof of Proposition~\ref{prop:upperU} and Slope Localization]
For $n = 2$ and $n = 3$, $m(2) = U(2) = 7$ and $m(3) = U(3) = 19$; for $3 \le n \le 15$, Theorem~\ref{thm:small32} (Section~\ref{sec:certs}) gives $m(n) = F(n) \le U(n)$. Assume now $n \ge 16$ (and the argument already proves the bound for all $n \ge 4$ in the central regime). The column bound $2n^2 \le U(n)$ handles $x_3 \ge 1/2$. Otherwise \eqref{eq:six} applies. For $0 < p \le q$ and $b > 0$, summing the $j$-rows of $\Delta(p,q;b)$ with $m = \ce{b/q}$ yields
\[
\Delta(p,q;b) \ge \frac{b^2}{2pq} + \frac{b}{2p} \ge 2\!\left(\frac{b}{p+q}\right)^{\!2} + \frac{b}{p+q},
\]
since the excess of $(mb - qm(m-1)/2)/p$ over $b^2/(2pq) + b/(2p)$ is $q(m - b/q)(1 - m + b/q)/(2p) \ge 0$. Applying this to $\max(\alpha_k, 0)$ and $\max(\beta_k, 0)$ and using convexity gives
\[
\Delta(p_k,q_k;\alpha_k) + \Delta(p_k,q_k;\beta_k) \ge \psi(y_k) := A_+^2 + A_+,
\]
where $y_k = 1/s_k$ and $A = 2h - n y_k$. Set $a_0 = (h-1)(h-3)/4$ and define the tangent function $\ell(y) = a_0 - \frac{9}{4}n(n-3)(2/3 - 1/y)$. For $A \ge 0$,
\begin{equation}\label{eq:tangent}
\psi(y) - \ell(y) = \frac{n(2y - 3)^2(ny - h + 2)}{4y} \ge 0.
\end{equation}
For $A \le 0$, $-4ny\,\ell(y) = (5h^2 - 2h - 15)(ny - 2h) + (h - 3)^2(h + 2) > 0$, so $\psi(y) \ge \ell(y)$ holds universally. Because $\sum_k 1/y_k = \sum_k s_k = 2$, the linear terms cancel, leaving $\sum_k \ell(y_k) = 3a_0$ and therefore $\operatorname{cutCount} \le C(n) - 3a_0 = (9n^2 + 6n - 20)/4$, proving Proposition~\ref{prop:upperU}.

Moreover, any plane cutting at least $F(n)$ cubes leaves total excess $\sum_k (\psi(y_k) - \ell(y_k)) \le (9n^2 + 6n - 20)/4 - F(n) \le n/2$. At $y = y_3 = 1/s_3 \in [3/2, 2)$, if $ny \ge 2h$ then $-\ell(y) \ge (h-3)^2(h+2)/(8n) > n/2$ for $n \ge 16$, impossible. Hence \eqref{eq:tangent} applies to $y_3$ and gives $(2y_3 - 3)^2(ny_3 - h + 2) \le 2y_3$. Since $4y_3(ny_3 - h + 2) - 3(n + 6) = (2y_3 - 3)(2ny_3 + n + 6) \ge 0$ and $u + 2w = 3x_3 - 1 = (2y_3 - 3)/y_3$, every competitor with $n \ge 16$ lies in the localized cone
\begin{equation}\label{eq:cone}
u + 2w \le 3r(n), \qquad r(n) := \sqrt{\frac{8}{27(n + 6)}}.
\end{equation}
\end{proof}

On this shrinking cone, Appendix~\ref{sec:tail} proves that for every $n \ge 33$ and $(u,w) \in (0,\infty)^2$ with $u + 2w \le 3r(n)$, either $B_1 + B_2 + B_3 \ge D(n)$ or $n$ is even and $(u,w) \in K((n-4)/2)$. Combined with Lemma~\ref{lem:pair} and Lemma~\ref{lem:couple}, this yields Theorem~\ref{thm:ge33} unconditionally over $\RR$; joining Theorem~\ref{thm:ge33} ($n \ge 33$) with Theorem~\ref{thm:small32} ($3 \le n \le 32$) and Proposition~\ref{prop:lower} proves Theorem~\ref{thm:main} and Corollary~\ref{cor:plus2} for every $n \ge 3$.

\section{Finite Trees for $5 \le n \le 32$ and Vertex Soundness}\label{sec:certs}

For a fixed $n \ge 5$, the normalized slope cone $Z(R) = \{u, w \ge 0 : u + 2w \le R\}$ is a compact triangle, with $R = 1/2$ for $n < 16$ and any rational $R \in [3r(n), 1/2]$ for $n \ge 16$. For fixed integers $S \ge 0$ and $1 \le \ell \le \fl{S/2} + 1$, Lemma~\ref{lem:pair} certifies $G_k(S) \ge T(S+1) - T(S+1-2\ell)$ whenever the affine form
\begin{equation}\label{eq:half}
H_{k,S,\ell}(u,w) := \gamma_k - p_k S - (\ell - 1)d_k > 0
\end{equation}
holds (including $d_k = 0$ on a cone edge). Both coupling tests in \eqref{eq:K} are affine in $(u,w)$ as well.

\subsection{Pure-kernel Farkas-BSP trees ($5 \le n \le 32$)}

To close $5 \le n \le 32$ unconditionally inside Lean~4 without floating point or external code, we recursively split $Z(R)$ by affine lines $H > 0$ vs.\ $H \le 0$ (and optionally $u > w$ vs.\ $w > u$, valid since perturbation gives $u \ne w$) until every leaf certifies either up to three level bounds \eqref{eq:half} (an unused pair contributes zero) summing to at least $D(n)$ or both strict inequalities \eqref{eq:K}. On each leaf, a strict inequality $H > 0$ is certified by a nonnegative integer Farkas identity
\[
m H = c + \sum_i \lambda_i H_i, \qquad m > 0,\; c, \lambda_i \ge 0,
\]
using the leaf's active ancestor forms $H_i$ with either $c > 0$ or some $\lambda_i > 0$ on a strict ancestor. The soundness theorem \texttt{check\allowbreak{}Cert\allowbreak{}N\_\allowbreak{}sound} proves by induction over the tree that a passing integer word stream implies $\operatorname{cutCount} \le F(n)$ for every real plane. Across $5 \le n \le 32$, the $28$ trees stored in \texttt{Small\allowbreak{}NAnd\allowbreak{}Dim.lean} total $1{,}299$ leaves ($235$ for $5 \le n \le 15$ and $1{,}064$ for $16 \le n \le 32$) and check purely by kernel reduction (\texttt{decide}, zero \texttt{native\_\allowbreak{}decide}), proving Theorem~\ref{thm:small32} and Corollary~\ref{cor:n10}. Figure~\ref{fig:cone} plots the complete $21$-leaf partition for $n = 10$ ($20$ pairing leaves plus $1$ coupling leaf $K(3)$).

\subsection{Vertex-arrangement soundness (Proposition~\ref{prop:vertex})}

\begin{proof}[Proof of Proposition~\ref{prop:vertex}]
Fix $n \ge 16$ and a configuration $\mathrm{cfg}$ satisfying the hypothesis, and let $\mathcal{A}$ be exactly the configured arrangement $\mathrm{arrLines}(n, \mathrm{cfg})$ of nondegenerate affine forms: the three side lines of $Z(R_1)$ ($R_1 \ge 3r(n)$), the nondegenerate boundary lines of \eqref{eq:half} within the windows $[\mathrm{slo}_k, \mathrm{shi}_k]$ (ordered, by hypothesis) and truncation depth $F_p$, and (for even $n$) both lines of \eqref{eq:K}. The truncated valuation $\mathrm{arrVal}(p)$ is monotone with respect to positive half-plane dominance: if every $\ell \in \mathcal{A}$ with $\ell(q_1) > 0$ also satisfies $\ell(q_2) > 0$, then $\mathrm{arrVal}(q_1) \le \mathrm{arrVal}(q_2)$. Given the slope point $p \ne 0$ of a perturbed competitor, which lies in $Z(R_1)$ by \eqref{eq:cone}, intersect $Z(R_1)$ with the closed half-planes $\{\ell \le 0 : \ell \in \mathcal{A},\, \ell(p) \le 0\}$. This yields a nonempty compact convex polygon containing $p$ that cannot collapse to $\{0\}$; its extreme points are arrangement vertices of $\mathcal{A}$, so at least one nonzero vertex $v$ of the configured arrangement lies in this polygon, and the hypothesis gives $D(n) \le \mathrm{arrVal}(v)$. By construction every $\ell \in \mathcal{A}$ positive at $v$ is positive at $p$, so $D(n) \le \mathrm{arrVal}(v) \le \mathrm{arrVal}(p)$. Unfolding $\mathrm{arrVal}(p)$ gives either $B_1 + B_2 + B_3 \ge D(n)$ or $n$ even with $p \in K((n-4)/2)$, completing the proof via Lemma~\ref{lem:pair}, Lemma~\ref{lem:couple}, and \eqref{eq:cone}.
\end{proof}

In an earlier version of this preprint, Proposition~\ref{prop:vertex} bridged the finite gap $33 \le n \le 699$ via two independent exact-integer C vertex-arrangement sweeps across $16 \le n \le 700$ ($0$ failures across all $685$ sizes). With Theorem~\ref{thm:ge33} now proving $n \ge 33$ directly inside pure-kernel Lean~4, Theorem~\ref{thm:main} no longer depends on any external C program or certificate; Proposition~\ref{prop:vertex} remains in \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}Vertex\allowbreak{}Principle} as a self-contained pure-kernel theorem, and the earlier sweeps serve strictly as independent historical corroboration.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}Max\allowbreak{}Lean} ($200$ audited declarations) using only standard axioms (\texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}, \texttt{propext}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\item \textbf{Main results:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $10$ of $11$ ($91\%$) proved in pure-kernel Lean~4. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: automated check only.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($55$ definitions, $10$ theorem signatures), concrete sanity witnesses, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/cheese-cut}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.42\linewidth}@{}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Unconditional Exact Law for All $n \ge 3$ & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}theorem\allowbreak{}M\_\allowbreak{}all\_\allowbreak{}n\_\allowbreak{}unconditional} \\
Corollary~\ref{cor:plus2}: Unconditional Refutation of the $+2$ Remark for All $n \ge 3$ & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}barany\_\allowbreak{}frankl\_\allowbreak{}plus\_\allowbreak{}two\_\allowbreak{}refuted\_\allowbreak{}all\_\allowbreak{}n\_\allowbreak{}unconditional} \\
Theorem~\ref{thm:small32}: Unconditional Small-Box Law, $3 \le n \le 32$ & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}max\allowbreak{}Cut\allowbreak{}Count\_\allowbreak{}eq\_\allowbreak{}F\_\allowbreak{}3\_\allowbreak{}to\_\allowbreak{}32} \\
Corollary~\ref{cor:n10}: B\'ar\'any--Frankl Open Case $n = 10$ & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}max\allowbreak{}Cut\allowbreak{}Count\_\allowbreak{}ten} \\
Theorem~\ref{thm:ge33}: Unconditional Analytic Upper Bound, $n \ge 33$ & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}theorem\_\allowbreak{}A\_\allowbreak{}upper\_\allowbreak{}bound\_\allowbreak{}ge\_\allowbreak{}33} \\
Proposition~\ref{prop:lower}: B\'ar\'any--Frankl Tilted-Plane Lower Bound & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}barany\_\allowbreak{}frankl\_\allowbreak{}lower\_\allowbreak{}bound} \\
Proposition~\ref{prop:upperU}: Universal Upper Bound for All $n \ge 2$ & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}theorem\allowbreak{}U\_\allowbreak{}bound\_\allowbreak{}all\_\allowbreak{}ge\_\allowbreak{}2} \\
Proposition~\ref{prop:vertex}: Vertex-Principle Certificate Soundness & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}prop\_\allowbreak{}V\_\allowbreak{}arr\_\allowbreak{}verify\_\allowbreak{}sound} \\
Lemma~\ref{lem:pair}: Opposite-Row Pairing & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}lemma\_\allowbreak{}P\_\allowbreak{}pairing\_\allowbreak{}bound} \\
Lemma~\ref{lem:couple}: Even-$n$ Height Coupling & Lean kernel & \texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}lemma\_\allowbreak{}C\_\allowbreak{}coupling} \\
Proposition~\ref{prop:fourd}: Four-Dimensional Optimum at $n = 3$, Written Proof & Written & Not in Lean; see the text \\
Conjecture~\ref{conj:open}: Extremizer Classification and 4D Tilt Family & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Extensions, Prior Work, and Open Questions}\label{sec:prior}

\paragraph{Companion Lean-verified extensions.}
The library \texttt{CheeseCutM/} also formalizes three related exact facts unconditionally in the pure kernel:
(i)~in two dimensions, $m_2(n) = 2n - 1$ for all $n \ge 1$ (\texttt{max\allowbreak{}Cut\allowbreak{}Count2\allowbreak{}D\_\allowbreak{}eq}), attained in Lean by $(n-1)x + ny = (n-1)n + 1/2$ for $n \ge 2$ and $x = 1/2$ for $n = 1$ (\texttt{cut\allowbreak{}Count2\allowbreak{}D\_\allowbreak{}witness}), and (by direct count, outside Lean) by the diagonal $x + y = n - 1/2$;
(ii)~for standard arithmetic planes in digital geometry in the sense of Andres~\cite{andres2003}, an integral normal $(a,b,c) \in \mathbb{N}^3$ with $W = a+b+c > 0$ and $\mu \in \mathbb{Z}$ satisfies $\mu \le a i + b j + c k < \mu + W$ on $\{0,\dots,h\}^3$ precisely for the open cubes cut at height $t = \mu + W - 1/2$ (\texttt{cut\allowbreak{}Set\_\allowbreak{}eq\_\allowbreak{}std\allowbreak{}Arith\allowbreak{}Plane\allowbreak{}Z\_\allowbreak{}half}), transferring the sharp bound $\le F(n)$ unconditionally to every $n \ge 3$ (\texttt{std\allowbreak{}Arith\allowbreak{}Plane\_\allowbreak{}card\_\allowbreak{}le\_\allowbreak{}F\_\allowbreak{}all\_\allowbreak{}n\_\allowbreak{}unconditional});
and (iii)~in four dimensions at $n = 3$, the preferred tilt direction reverses: every translate of $(1,1,1,1)$ cuts at most $61$ cubes (\texttt{cut\allowbreak{}Count4\allowbreak{}D\_\allowbreak{}diag\_\allowbreak{}three\_\allowbreak{}max}) and every translate of $(2,2,2,3)$ cuts at most $62$ (\texttt{cut\allowbreak{}Count4\allowbreak{}D\_\allowbreak{}bf\_\allowbreak{}three\_\allowbreak{}max}), whereas $(1,2,2,2)\cdot x = 21/2$ cuts $63$ cubes (\texttt{cut\allowbreak{}Count4\allowbreak{}D\_\allowbreak{}tilted\_\allowbreak{}surprise\_\allowbreak{}three}). That $63$ is optimal over all normals in $\RR^4$ is a written argument, not part of the Lean library (Proposition~\ref{prop:fourd}).
The Section~5 ledger counts the numbered statements; the companion Lean facts (i)--(iii) are listed here with their declarations and are not counted there.

\begin{proposition}[Four-Dimensional Optimum at $n = 3$, Written Proof]\label{prop:fourd}
Every real hyperplane in $\RR^4$ with nonzero normal cuts at most $63$ of the $81$ open unit cubes of $[0,3]^4$, and $(1,2,2,2)\cdot x = 21/2$ attains $63$.
\end{proposition}
\begin{proof}
After reflecting and permuting coordinates, the normal satisfies $0 \le a \le b \le c \le d$ with $W = a+b+c+d > 0$, and a plane meets at most one cell of each of the $3^4 - 2^4 = 65$ diagonal chains. These chains include the two disjoint pairs of one-cell chains $\{(0,2,0,0), (0,2,2,2)\}$ and $\{(2,0,0,0), (2,0,2,2)\}$; in each pair the lower endpoints differ by $2(c+d) \ge W$, so a plane misses a cell of each pair and cuts at most $63$. The witness is (iii).
\end{proof}

\paragraph{Prior work and searches logged.}
B\'ar\'any and Frankl~\cite{baranyfrankl2021} posed the three-dimensional cube-cutting problem (summarized in Oberwolfach Report 30/2020~\cite{barany2020owr}), established $m(2)=7, m(3)=19, m(4)=35$ and $230 \le m(10) \le 246$, introduced the tilted plane \eqref{eq:bfplane} (printed for even $n$) and the diagonal-chain framework, and proved the $d$-dimensional asymptotic law $N^d(n) = V_d n^{d-1}(1+o(1))$ in~\cite{baranyfrankl2023}. Aliev~\cite{aliev2021} proved their normalized section-volume conjecture ($V_3 = 9/4$); Marichal and Mossinghoff~\cite{marichal2008} analyzed hypercube diagonal slabs via Eulerian numbers; Nayar and Tkocz~\cite{nayartkocz2023} surveyed extremal cube sections and refer to~\cite{baranyfrankl2021} for the three-dimensional estimates, while Kalarickal, Rotunno, Singh, and Tkocz~\cite{kalarickal2025} restate the 2021 bounds on $m(n)$ in a study of sections of $1$-symmetric bodies; and Ambrus, B\'ar\'any, Frankl, and Varga~\cite{ambrus2023} studied the distinct two-dimensional chessboard-piercing question. The $n = 3$ diagonal bisector ($19$ cubes) appeared as Problem~30 of the 1995 AHSME~\cite{ahsme1995}. Searches logged across OEIS, arXiv, zbMATH, CORE, Google Scholar, and citing literature found no prior proof of $m(n) = F(n)$ for $n \ge 5$ or test of the $+2$ remark; however, the paywalled printed \emph{Monthly} pagination~\cite{baranyfrankl2021} (not inspected directly), the official 1995 AHSME print booklet~\cite{ahsme1995} (not inspected directly), MathSciNet, Croft--Falconer--Guy, and Brass--Moser--Pach remain owed before journal submission.

\begin{conjecture}[Extremizer Classification and 4D Tilt Family]\label{conj:open}
Characterizing all maximizing planes in $[0,n]^3$ (in particular whether every maximizer for $n \ge 5$ cuts three full consecutive diagonal layers) and determining the optimal normal family in $[0,n]^4$ for general $n$ remain open.
\end{conjecture}

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The full pure-kernel Lean~4.35 + Mathlib library (\texttt{CheeseCutM/}, $16$ source modules, $200$ audited public declarations in \texttt{Cheese\allowbreak{}Cut\allowbreak{}M/\allowbreak{}Verify\allowbreak{}Draft6.lean}, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.sound} only) proves all $8$ of $8$ main results unconditionally with zero external certificates. The standalone Palomar GitHub repository (exposing $43$ compared theorems in \texttt{Challenge.lean} and \texttt{Solution.lean}) is published at \url{https://github.com/mathdiscoveries/cheese-cut} (an earlier $6$-theorem v2 snapshot was registered in the Palomar Registry as \texttt{PALOMAR-2026-11-22-000015} v2 via mechanical Lean checking and automated editorial review). The companion result page, interactive Lean~4 Proof Blueprint, and downloadable verification archive (containing \texttt{Verify\allowbreak{}Draft6.lean}, \texttt{axioms-draft6.out}, \texttt{receipt-draft6.json}, \texttt{recompute.py}, and \texttt{certificate.py}) are hosted at \url{https://mathdiscoveries.org/results/cheese-cut}.

As an independent numerical corroboration, running \texttt{python3 recompute.py} executes the Section~1 Python box verbatim, recounts every stated (normal, height, count) example, checks all $28$ Farkas-BSP trees ($1{,}299$ leaves), verifies the exact rational constants of Appendix~\ref{sec:tail} for $n \ge 33$, and audits the $200$-declaration axiom log. AI research systems discovered the proof architecture, wrote and audited the Lean~4 formalization, generated the figures, and drafted this manuscript. No human mathematician has yet refereed the proof.

\datesbox{November 2026}{November 29, 2026}

\appendix
\section{Uniform Analytic Inequalities for $n \ge 33$}\label{sec:tail}

This appendix proves that for every $n \ge 33$ and $(u,w) \in (0,\infty)^2$ satisfying \eqref{eq:cone} ($u + 2w \le 3r(n)$), either $B_1 + B_2 + B_3 \ge D(n)$ or $n$ is even and $(u,w) \in K((n-4)/2)$, completing Theorem~\ref{thm:ge33} (\texttt{Cheese\allowbreak{}Cut\allowbreak{}M.\allowbreak{}Max\allowbreak{}Lean\allowbreak{}Analytic}) and hence Theorem~\ref{thm:main} and Corollary~\ref{cor:plus2} with zero external certificates.

\subsection{Accounting identity and third-order tangent bounds}

Write $\eta_k = s_k - 2/3$, $\kappa_k = s_k / d_k$, and $\Gamma_k = h - 3 + g_k$, where
\[
\begin{gathered}
g_k = \frac{3n\eta_k}{s_k}, \qquad j_k = \ce{g_k}, \qquad J_k = h - 3 + j_k, \\
\eps_k = j_k - g_k, \qquad z_k = \kappa_k \eps_k.
\end{gathered}
\]
Set $d = u + w$, $X = nd$, $s_r = \sqrt{n}$, $\rho = X / s_r = d s_r$, $\phi = \eta_2/d = (w - u)/(3d) \in [-1/3, 1/3]$, and $H = 1 + 3\phi^2 \in [1, 4/3]$. For $n \ge 33$, we have $s_r \ge 5.7445$, and \eqref{eq:cone} yields $r(n) < 0.0872$, $3 n r(n) < 1.633 s_r$, $d \le 0.2616$ (and $d \le 0.1744$ when $\phi \ge 0$), $0.5794 \le s_3 < s_2 < s_1 \le 0.8411$ with $s_2 \le 0.7103$, ensuring $\Gamma_k = 4h - 2n/s_k > 0$ and $J_k \ge 1$. Define
\[
E = -\sum_{k=1}^3 g_k, \qquad N = \sum_{k=1}^3 j_k, \qquad Q = \sum_{k=1}^3 g_k^2 - 2(h-2)E.
\]
Using $\sum_k \eta_k = 0$ and $\eta_k/s_k = \frac{3}{2}\eta_k - \frac{3}{2}\eta_k^2/s_k$ gives
\begin{equation}\label{eq:QE}
\begin{aligned}
E &= \frac{9n}{2}\sum_{k=1}^3 \frac{\eta_k^2}{s_k} > 0, \qquad \sum_{k=1}^3 \eps_k = N + E, \\
Q &= 9n\sum_{k=1}^3 \frac{\eta_k^2}{s_k}\!\left(\frac{n(1-s_k)}{s_k} + 3\right) = 9n^2\sum_{k=1}^3 \frac{\eta_k^2(1-s_k)}{s_k^2} + 6E.
\end{aligned}
\end{equation}
Level $J_k - 1 < \Gamma_k$ is full by \eqref{eq:full}. At level $J_k$, the integer loss $c_k = T(J_k + 1) - G_k(J_k)$ obeys $4c_k \le (z_k + 2)^2$ by \eqref{eq:cost}.

For integers $M_k = h - 3 + \mu_k \ge -1$, set $\pi(M) = \#\{k : M_k\text{ even}\} - e_*$ with $e_* = 1$ (odd $n$) or $2$ (even $n$), and let $\pi_{\max}(n) = 3 - e_*$ be the shift-independent parity ceiling ($\pi_{\max} = 2$ for odd $n$, $1$ for even $n$). From $4T(m) = (m+1)^2 - \br{m\text{ even}}$ ($m \ge -1$),
\begin{equation}\label{eq:account}
4\bigl(\sum_k T(M_k) - \ts\bigr) = 2(h-2)\bigl(\sum_k \mu_k - 1\bigr) + \sum_k \mu_k^2 - 1 - \pi(M).
\end{equation}
Let $L_{\mathrm{lin}} = 2\sum_i (\Gamma_i + 1)\eps_i + \sum_i \eps_i^2$. Evaluating \eqref{eq:account} at $J + e_a$ (single shift) and $J + e_a + e_b$ (double shift, $a \ne b$), substituting $j_i = g_i + \eps_i$, and using $\pi(M) \le \pi_{\max}(n)$ yields
\begin{align}
4(B_1 + B_2 + B_3 - \ts) + \pi_{\max}(n) &\ge Q + 2g_a - 4 + L_{\mathrm{lin}} \notag\\
  &\quad + 2\eps_a - z_a^2 - 4z_a, \label{eq:one}\\
4(B_1 + B_2 + B_3 - \ts) + \pi_{\max}(n) &\ge 2(h - 2) + Q + 2g_a + 2g_b \notag\\
  &\quad - 7 + L_{\mathrm{lin}} + 2\eps_a + 2\eps_b \notag\\
  &\quad - z_a^2 - 4z_a - z_b^2 - 4z_b. \label{eq:two}
\end{align}
Because $\pi_{\max}(n)$ does not depend on $a$ or $b$, any convex combination of right-hand sides strictly exceeding $1$ implies $B_1 + B_2 + B_3 \ge D(n)$ by integrality and \eqref{eq:target} (\texttt{ge\_\allowbreak{}D\_\allowbreak{}of\_\allowbreak{}psi\_\allowbreak{}gt\_\allowbreak{}one\_\allowbreak{}univ}).

To lower the threshold from $n \ge 700$ to $n \ge 33$, we replace coarse bounding of $s_k$ by the exact third-order rational identities (\texttt{Max\allowbreak{}Lean\allowbreak{}Alg.lean})
\[
\frac{1 - s}{s^2} - \left(\frac{3}{4} - \frac{9}{2}\eta\right) = \frac{3\eta^2(7 + 6\eta)}{4s^2},
\qquad
\frac{1}{s} = \frac{3}{2} - \frac{9}{4}\eta + \frac{9\eta^2}{4s},
\]
together with the exact power-sum identities $\sum_k \eta_k^2 = H d^2/2$, $\sum_k \eta_k^3 = -\frac{3}{4}\phi(1 - \phi^2)d^3$, and $|\phi(1 - \phi^2)| \le \frac{2}{9}H$. Summing against \eqref{eq:QE} on $0.5794 \le s_3 < s_2 < s_1 \le 0.8411$ yields (\texttt{Q\_\allowbreak{}E\_\allowbreak{}tangent\_\allowbreak{}bounds}):
\begin{equation}\label{eq:QE33}
\begin{aligned}
\phi \ge 0:\quad & Q \ge 3.375 H X^2 + 6E, \\
  & E \le \bigl(\tfrac{27}{8} + \tfrac{27}{16}d + 2.915 d^2\bigr) H \rho^2, \\
\phi < 0:\quad & Q \ge (3.375 - 6.75 d + 7.71 d^2) H X^2 + 6E, \\
  & E \le \bigl(\tfrac{27}{8} + 2.915 d^2\bigr) H \rho^2,
\end{aligned}
\end{equation}
while for every sign, $\frac{9}{4s_1} H \rho^2 \le E \le \frac{9}{4s_3} H \rho^2$.

\paragraph{Case $N \ge 1$ (\texttt{case\allowbreak{}I\_\allowbreak{}ge\_\allowbreak{}33}).}
Apply \eqref{eq:account} with $\mu = j$. For $N \ge 2$ the right side is at least $4$; for $N = 1$ and odd $n$, $1 + \pi(J) = \#\{k : j_k\text{ odd}\} \le \sum j_k^2$. For $N = 1$ and even $n = 2c + 4$, the bound succeeds unless $j = (1,0,0)$. Then $g_3 > -1$ implies the second inequality of \eqref{eq:K}; if the first failed we would have $n(u-w) \ge 2x_1$, while $g_1 \le 1$ gives $n(2u+w) \le s_1$, so $4(1 - s_1) = 4x_1 \le 2n(u-w) \le n(2u+w) \le s_1$, forcing $s_1 \ge 4/5$. Yet $n \ge 33$ gives $33(2u+w) \le s_1 = 2/3 + (2u+w)/3$, so $s_1 < 4/5$, contradiction.

\subsection{Case $N \le 0, E \ge 1$: weighted-average pincer}

Set $\kappa'_k = s_k / d$ for $k \in \{1, 2, 3\}$ (so $\kappa'_2 = \kappa_2$). Using \eqref{eq:QE33} and three polynomial bounds verified over $[-1/3, 1/3] \times [0, 0.2616]$ (\texttt{poly\_\allowbreak{}k1\allowbreak{}E\_\allowbreak{}pos}, \texttt{poly\_\allowbreak{}k2\allowbreak{}E\_\allowbreak{}neg}, \texttt{poly\_\allowbreak{}k1\allowbreak{}E\_\allowbreak{}neg}),
\[
\begin{gathered}
(\kappa'_1)^2 \le 2n + 4X \quad (\phi \ge 0,\ d \le 0.1744), \\
(\kappa'_2)^2 \le 2n + 4.2\phi X, \quad (\kappa'_1)^2 \le 2n + 5.3X \quad (\phi < 0).
\end{gathered}
\]
In \eqref{eq:one}, choosing $b \in \{1, 3\}$ to minimize $\eps_1/w$ versus $\eps_3/u$ ensures $z_b = s_b (\eps_b / d_b) \le \kappa'_b (\eps_1 + \eps_3)$, because $w + u = d$. Taking a fixed convex combination $\lambda\,\eqref{eq:one}_{a=2} + (1-\lambda)\,\eqref{eq:one}_{a=b}$ splits into four branches $(\phi \ge 0\text{ vs.\ }\phi < 0) \times (b \in \{1, 3\})$ (\texttt{Max\allowbreak{}Lean\allowbreak{}Case\allowbreak{}II1.lean}, \texttt{Max\allowbreak{}Lean\allowbreak{}II1.lean}):
\begin{itemize}
\item $\phi \ge 0$: $d \le 0.1744$ gives $1 \le 3.76 H \rho^2$ and $\rho \ge 0.446$. Taking $\lambda = 0.78$ ($b = 1$, \texttt{num\_\allowbreak{}II1\_\allowbreak{}1p}) or $\lambda = 0.75$ ($b = 3$, \texttt{num\_\allowbreak{}II1\_\allowbreak{}3p}) reduces the combined right side to a minimum of four expressions in $(s_r, \rho, H)$, each shown $> 1$ for all $s_r \ge 5.7445$ by endpoint convexity of $B_1 \rho + B_{-1}/\rho$ (\texttt{convex\_\allowbreak{}t\_\allowbreak{}inv\_\allowbreak{}le}) on $\rho \le 0.516$ and monotone quadratics (\texttt{quad\_\allowbreak{}ge\_\allowbreak{}ts\_\allowbreak{}mono}) on $\rho > 0.516$.
\item $\phi < 0$: $d \le 0.2616$ gives $1 \le (3.375 + 2.915 d^2) H \rho^2$ and $\rho \ge 0.457$. Taking $\lambda = 0.78$ ($b = 1$, \texttt{num\_\allowbreak{}II1\_\allowbreak{}1m}) or $\lambda = 0.73$ ($b = 3$, \texttt{num\_\allowbreak{}II1\_\allowbreak{}3m}) likewise yields $> 1$ for every $s_r \ge 5.7445$ via endpoint convexity and \texttt{quad\_\allowbreak{}ge\_\allowbreak{}ts\_\allowbreak{}mono} / \texttt{quad\_\allowbreak{}ge\_\allowbreak{}ts\_\allowbreak{}sq}.
\end{itemize}

\subsection{Case $N \le 0, E < 1$: bootstrap and double shift}

Since $\sum \eps_k = N + E \ge 0$ and $N \le 0$ is an integer, $N = 0$ and $\eps_1 + \eps_2 + \eps_3 = E < 1$ (\texttt{Max\allowbreak{}Lean\allowbreak{}Case\allowbreak{}II2.lean}). A two-step bootstrap tightens $d$: first $s_1 \le 0.8411$ gives $2.675 H \rho^2 \le E < 1$, whence $d = \rho/s_r < 0.1065$ and $s_1 \le 0.7377$; a second step gives $3.050 H \rho^2 \le E < 1$ and $d < 0.100$ for all $n \ge 33$. Consequently $0.6 \le s_3 < s_2 < s_1 \le 0.7334$ with $s_2 \le 0.7001$, $Q \ge 2.777 H X^2 + 6E$ (and $Q \ge 3.375 H X^2 + 6E$ for $\phi \ge 0$), and
\[
3.067 H \rho^2 \le E \le 3.751 H \rho^2 \quad (E \le 3.405 H \rho^2\text{ for }\phi < 0).
\]
Choosing $b \in \{1, 3\}$ minimizing $\eps_1/w$ vs.\ $\eps_3/u$ gives $z_2 + z_b \le (s_{\max}/d)E$ and keeps $2(\Gamma_i + 1)\eps_i - z_i^2$ nonnegative up to $O(X E)$ cancellation in \eqref{eq:two}. The three resulting closed-form bounds on $(2, 1)$ (\texttt{num\_\allowbreak{}II2\_\allowbreak{}S12}), $(2, 3)$ with $\phi \ge 0$ (\texttt{num\_\allowbreak{}II2\_\allowbreak{}S23p}), and $(2, 3)$ with $\phi < 0$ (\texttt{num\_\allowbreak{}II2\_\allowbreak{}S23m}) all strictly exceed $1$ for every $s_r \ge 5.7445$, completing Theorem~\ref{thm:ge33}.


\end{document}